\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}

\newtheorem{lem}{Lemma}[section]
\newtheorem{prop}[lem]{Proposition}

\theoremstyle{definition}

\newtheorem*{question}{Question}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\avg}{\tfrac13\sum_{i=1}^3}
\newcommand{\dest}[2]{\hyperref[#1]{#2}}
\newcommand{\prooftarget}[1]{\phantomsection\label{#1}}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{21 December 2026}

\title[Translation-robust Gaussian convex order]{Translation-robust Gaussian convex order without Gaussian block realization}
\hypersetup{pdftitle={Translation-robust Gaussian convex order without Gaussian block realization},pdfauthor={Eren Ercan}}
\begin{document}
\begin{abstract}
A Gaussian law can lie below a mixture in convex order under every translation of the components preserving the mean, even when no joint Gaussian coupling of the centred components has an average with covariance dominating that of the source. We prove this for three equally weighted components in the plane, including examples with positive definite covariances. For the three directions at angles $120^\circ$ apart, the centred comparison starts at scale $\sqrt3$, the comparison under all translations starts strictly between $\sqrt3$ and $2$, and the block covariance condition starts at $2$.

The converse holds for several observations with a common component label when translations may be chosen separately in the different observations. For $n$ components in dimension $d$, it suffices to take $k$ observations with $(k-1)d\ge\min\{n-1,d(d+1)/2\}$. Two observations suffice in the planar example.
\end{abstract}
\maketitle
\advance\abovedisplayskip by -1pt
\advance\belowdisplayskip by -1pt
\tableofcontents
\medskip
\begin{center}
\textsc{Principal results}\par\smallskip
\small
\renewcommand{\arraystretch}{1.19}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.327\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{.167\linewidth}@{}}
\toprule
\textbf{Hypotheses} & \textbf{Conclusion} & \textbf{Result / proof}\\
\midrule
Three unit vectors at $120^\circ$, equal weights & All translations pass below the Gaussian block threshold, also after adding common noise & \dest{eqthree}{Theorem A}, \dest{proofA}{proof}\\
$k$ observations with one label and separate translations & The block condition is equivalent to all shifts if $(k-1)d\ge\min\{n-1,d(d+1)/2\}$ & \dest{copies}{Theorem B}, \dest{proofB}{proof}\\
Planar scale $2-10^{-5000}$ & An explicit counterexample with a uniform estimate for all convex tests & \dest{quant}{Proposition \ref*{quant}}\\
Centred and translated tests & Sharp centred scale and a strict lower bound relative to it & \dest{scales}{Proposition \ref*{scales}}\\
Arbitrary component covariances & Dual formulations for both tests & \dest{dual}{Lemma \ref*{dual}}, \dest{leg}{Lemma \ref*{leg}}\\
\bottomrule
\end{tabularx}
\end{center}
\clearpage
\section{Three comparisons for the same mixture}
A natural way to prove a convex inequality for a mixture is to couple its components and apply Jensen's inequality to their average. Translating the components so that the weighted mean stays put leaves this proof unchanged. Does success under \emph{every} such translation force the existence of a single coupling of this kind?

Write $\mu\preceq_{\rm cx}\nu$ for comparison of integrals of convex functions, with $\mu$ on the smaller side. We work with integrable laws. Finite convex Lipschitz tests suffice, since a finite convex function is the increasing limit of finite maxima of affine minorants, with the first minorant giving an integrable lower bound.

Let $\Sigma,A_1,\ldots,A_n$ be real positive semidefinite $d\times d$ matrices and let the positive weights $p_i$ sum to one. We distinguish
\begin{align}
 &\exists\text{ jointly Gaussian }Y_i\sim N(0,A_i)
 \quad\text{with}\quad\operatorname{Cov}\Big(\sum_i p_iY_i\Big)\succeq\Sigma,\tag{B}\label{B}\\
 &N(0,\Sigma)\preceq_{\rm cx}\sum_i p_iN(x_i,A_i)
 \qquad\text{for every }\sum_i p_ix_i=0,\tag{S}\label{S}\\
 &N(0,\Sigma)\preceq_{\rm cx}\sum_i p_iN(0,A_i).\tag{C}\label{C}
\end{align}
The first two conditions are (1.5) and (1.6) of Jourdain and Pag\`es \cite{JP}. Indeed the covariance of a joint Gaussian vector is a positive block matrix with diagonal blocks $A_i$. Condition \eqref{B} implies \eqref{S} by adding independent Gaussian noise to the source to match the covariance of the average and then applying Jensen. Taking zero shifts gives \eqref{C}.

Gu\'eant \cite{Gueant} proves that testing all projections suffices for the centred comparison with two components. See also Jourdain \cite{Jourdain} on the two-component coupling problem. Here we ask for the converse of the first implication with three components, retaining the universal quantifier over translations.

Set $d=2$, $n=3$, $p_i=1/3$, $\Sigma=I_2$ and $A_i=c^2u_i u_i^T$ for $c\ge0$, where
\begin{equation}\label{frame}
 u_1=(1,0)^T,\qquad u_2=(-1/2,\sqrt3/2)^T,\qquad
 u_3=(-1/2,-\sqrt3/2)^T .
\end{equation}
Let $\Phi$ and $\varphi$ be the standard normal distribution function and density.
\begin{thm}\label{eqthree}
In \eqref{frame}, conditions \eqref{C}, \eqref{S} and \eqref{B} hold on closed rays with respective left endpoints $\sqrt3,c_*,2$, where
\[
 \sqrt3 < \sqrt3\exp\!\big(\tfrac12[\Phi^{-1}(2/3)]^2\big)
 \ \le c_*\le 2-10^{-5000}<2.
\]
For $c=2-10^{-5000}$, adding $(2-c)^2 I_2/100$ to every covariance, including the source, preserves \eqref{S} and the failure of \eqref{B}.
\end{thm}

The strict gap at $2$ is the main point. The three coefficients representing any fixed planar vector admit a common additive shift. One choice controls Gaussian tails uniformly over component translations. Another choice forces rigidity if a sequence of convex tests were to approach equality. Section~\ref{sec:rigid} proves the gap by compactness. Section~\ref{sec:explicit} gives the explicit upper bound using inequalities alone.

\section{Two dual descriptions}\label{sec:dual}
Write $\|M\|_*$ for the sum of the singular values of $M$. The first description will also identify which information additional observations must retain.
\begin{lem}\label{dual}
Condition \eqref{B} is equivalent to each of the following assertions.
\begin{align}
 &\Sigma^{1/2}=\sum_i p_i A_i^{1/2}U_i\quad\text{for some }\|U_i\|_{\op}\le1,\label{contractions}\\
 &\|L\Sigma^{1/2}\|_*\le\sum_i p_i\|LA_i^{1/2}\|_*
 \quad\text{for every real }d\times d\text{ matrix }L.\label{nuc}
\end{align}
\end{lem}
\begin{proof}
Factor the joint covariance into a Gram matrix with block rows $C_i$, and put $C=\sum_i p_i C_i$. Since $CC^T\succeq\Sigma$, the map $C^T x\mapsto\Sigma^{1/2}x$ is a well-defined contraction. Extend it by zero on the orthogonal complement and transpose to obtain a contraction $V$ with $CV=\Sigma^{1/2}$. Writing $C_i=A_i^{1/2}V_i$ by polar decomposition gives \eqref{contractions} with $U_i=V_i V$. Conversely take independent standard Gaussian vectors $G,G_1,\ldots,G_n$ and set
\[
 Y_i=A_i^{1/2}\big(U_iG+(I-U_iU_i^T)^{1/2}G_i\big).
\]
The common term in the average is $\Sigma^{1/2}G$, proving \eqref{B}.

The triangle inequality and the ideal property of the nuclear norm give \eqref{nuc} from \eqref{contractions}. Conversely the compact convex set of sums on the right of \eqref{contractions} has support function $\sum_i p_i\|LA_i^{1/2}\|_*$ for the pairing $M\mapsto\tr(LM)$. Since $\tr(L\Sigma^{1/2})\le\|L\Sigma^{1/2}\|_*$, separation gives \eqref{contractions}.
\end{proof}

\begin{lem}\label{leg}
For a finite convex Lipschitz function $f$ put $P_A f(x)=\E f(x+N_A)$ with $N_A\sim N(0,A)$. Then \eqref{S} holds if and only if
\[
 (P_\Sigma f)^*(y)\ge\sum_i p_i(P_{A_i} f)^*(y)\qquad(y\in\R^d)
\]
for every such $f$, where the star denotes convex conjugation.
\end{lem}
\begin{proof}
Translating $f$ gives the equivalent family $P_\Sigma f(x)\le I_f(x)$, where
\[
 I_f(x)=\inf_{\sum p_i x_i=x}\sum_i p_iP_{A_i}f(x_i).
\]
This convex function is finite by Jensen's lower bound $f(x)$ and the choice $x_i=x$. Its conjugate separates into the displayed sum. Finite convex functions on the whole space equal their biconjugates, giving both directions.
\end{proof}

\section{The centred threshold and a translated test}
\begin{prop}\label{scales}
For the frame \eqref{frame}, the thresholds for \eqref{C} and \eqref{B} are $\sqrt3$ and $2$. A necessary condition for \eqref{S} is $c\ge\sqrt3\exp([\Phi^{-1}(2/3)]^2/2)$.
\end{prop}
\begin{proof}
Write $G\sim N(0,I_2)$ and $g\sim N(0,1)$. The gauge of the hexagon $K=\operatorname{conv}\{\pm u_i\}$ is a norm. Put $R=\|G\|_K$. On an angular sector of aperture $\pi/3$ about a facet normal the gauge of a unit vector is $\cos\theta/\cos(\pi/6)$. Integrating over the angle gives
\[
 \E R=\sqrt{\pi/2}\,\frac3\pi\int_{-\pi/6}^{\pi/6}
 \frac{\cos\theta}{\cos(\pi/6)}\,\dd\theta
 =\sqrt{6/\pi}=\sqrt3\,\E|g|.
\]
Testing the gauge gives necessity. For sufficiency, write $\Psi(t)=\Pr(|g|\le t)$ for $t\ge0$. The Gaussian $S$-inequality of Lata{\l}a and Oleszkiewicz \cite{LO} gives that
$t\mapsto \Psi^{-1}(\Pr(R\le t))/t$
is nondecreasing on $(0,\infty)$, by comparing each dilate $tK$ with a strip of equal measure. Thus the distribution functions of $R$ and $\sqrt3|g|$ cross at most once, from below to above. Equality of means then gives $R\preceq_{\rm cx}\sqrt3|g|$ by integrating the tails above each threshold. Average a convex test $f$ over the symmetries of $K$, writing $\bar f$ for the average. The function $h(t)=\bar f(tu_1)$ is even and convex. Every $x$ lies in $\|x\|_K K$, so $\bar f(x)\le h(\|x\|_K)$. Taking expectations proves \eqref{C} at $\sqrt3$.

For \eqref{B}, $L=I_2$ in \eqref{nuc} requires $2\le c$. At equality $Y_i=2u_i u_i^TG$ have average $G$. For the translated test use $f(x)=\max_i u_i^Tx$ and $x_i=-su_i$. Since $f(tu_i)=3|t|/4+t/4$, the common component expectation is
\[
 \tfrac34\E|cg-s|-\tfrac14s.
\]
Its derivative is $3\Phi(s/c)/2-1$. The minimum at $s=c z$, $z=\Phi^{-1}(2/3)$, is $3c\varphi(z)/2$. Polar integration gives
$\E f(G)=\sqrt{\pi/2}\,(3/(2\pi))\int_{-\pi/3}^{\pi/3}\cos\theta\,\dd\theta
=3\sqrt3/(2\sqrt{2\pi})$.
Comparison proves the bound. Its value is about $1.90040904$.
\end{proof}
\section{A uniform gap below the block threshold}\label{sec:rigid}
\prooftarget{proofA}
\begin{proof}[Proof of Theorem~\ref{eqthree} apart from the explicit scale]
The three properties are closed under passage to limits in $c$, by the block criterion and by dominated convergence for Lipschitz tests at fixed shifts. They persist as $c$ increases by adding Gaussian noise in each direction. Proposition~\ref{scales} reduces the qualitative separation to $c_*<2$.

Suppose there are failures with $c_j\uparrow2$. For each failed comparison choose its shifts $x_{ji}$ and use finite convex Lipschitz witnesses $f_j$, subtract a supporting affine function at zero and scale so that $f_j\ge0$, $f_j(0)=0$, $\E f_j(G)=1$. Such tests suffice by increasing finite maxima of affine minorants. Write $g\sim N(0,1)$ and
\[
 F_j(y)=f_j(c_jy/2),\quad a_{ji}=2x_{ji}/c_j,\quad
 h_{ji}(t)=F_j(a_{ji}+2u_i t),\qquad
 \avg \E h_{ji}(g)<1.
\]
The equalities $\sum u_i=0$ and $\sum u_i u_i^T=3I/2$ give, for every $z\in\R$,
\begin{equation}\label{freedom}
 F_j(y)\le\avg h_{ji}(u_i^Ty+z).
\end{equation}
This free scalar is essential. Set $z$ to minus the midrange of the three inner products. Each shifted argument is at most $\sqrt3|y|/2$ in absolute value. A nonnegative convex $h$ with $\E h(g)\le3$ obeys
\[
 h(t)\le 3/\Pr(g\ge |t|)\le50(1+|t|)e^{t^2/2}.
\]
The first bound follows by choosing an outward half-line on which $h\ge h(t)$, or the opposite half-line if the subgradient points inward. The second follows by integrating the density from $|t|$ to $|t|+1/(1+|t|)$. Therefore
\begin{equation}\label{dom}
 F_j(y)\le 50(1+|y|)e^{3|y|^2/8}.
\end{equation}
Compact uniform bounds on finite convex functions give local equicontinuity. Take locally uniform limits $F,h_i$ on a subsequence. Since $2/c_j\to1$, \eqref{dom} supplies an integrable Gaussian majorant also for $f_j$ eventually, and $\E F(G)=1$. By Fatou and \eqref{freedom}, we have
\[
 1=\E F(G)\le \avg \E h_i(u_i^TG)\le 1 .
\]
The nonnegative continuous gap vanishes everywhere because the Gaussian law has full support. Thus $z=0$ minimizes the right side of \eqref{freedom} for every $y$ in the limit.

The triples $t_i=u_i^Ty$ fill precisely the plane $\sum t_i=0$. Minimisation in $z$ gives
\[
 h_1'(s)+h_2'(t)+h_3'(-s-t)=0\quad\text{for almost every }(s,t).
\]
Applying $\partial_s\partial_t$ distributionally gives $h_3'''=0$ (use the linear coordinates $s,-s-t$). Relabel to obtain three quadratics with identical quadratic coefficient. Nonnegativity and equality at zero imply $h_i(0)=0$, so $h_i(t)=a t^2$. Now $F(y)=a|y|^2/2$ and $\E F(G)=1$ force $a=1$.

But $F_j(a_{ji})=h_{ji}(0)\to0$ forces $a_{ji}\to0$. Otherwise convexity with the origin gives points on a fixed circle with values tending to zero, contradicting uniform convergence there. Hence $h_i(1)=F(2u_i)=2$, whereas $h_i(1)=1$. This proves the strict improvement. Increasing $c$ preserves (S) by adding componentwise Gaussian noise.

For nonsingular examples add $\varepsilon I$ to the source and each component covariance. Common convolution preserves (S). The strict violation of \eqref{nuc} persists for all small enough $\varepsilon>0$, for instance $\varepsilon=(2-c)^2/100$ when $1<c<2$. Indeed
$\sqrt{c^2+\varepsilon}+\sqrt\varepsilon\le c+2\sqrt\varepsilon<2\sqrt{1+\varepsilon}$.
\end{proof}

\section{A finite number of shifted observations}
In the $k$-copy comparison take product covariance in each component and in the source. Use one common component label for the whole observation. Allow arbitrary component shifts in $\R^{kd}$ with weighted sum zero, including different shifts in different copies.

In formulas we compare $N(0,I_k\otimes\Sigma)$ with
$\sum_i p_i N(x_i,I_k\otimes A_i)$ for every $\sum_i p_ix_i=0$.
The extra coordinates can record the particular matrix needed for one nuclear norm test. There is no requirement that they distinguish every label.

\begin{thm}\label{copies}
Under this definition the $k$-copy shifted test is equivalent to (B) whenever
\[
 (k-1)d\ \ge\ \min\{n-1,d(d+1)/2\}.
\]
For the three directions of Theorem \ref{eqthree}, two copies therefore force $c\ge2$, whereas one copy allows some $c<2$.
\end{thm}
\prooftarget{proofB}
\begin{proof}
Independent repetitions of a block coupling and Jensen give sufficiency for every $k$. For necessity fix $L$ in \eqref{nuc}, put $D_i=(L A_i L^T)^{1/2}$ and $\bar D=\sum_i p_iD_i$. Choose a linear isometric coding $b_i$ of $D_i-\bar D$ into the last $(k-1)d$ coordinates. Their span has dimension at most the displayed minimum. Shift only those coordinates, by $R b_i$.

By Strassen's martingale theorem \cite{Strassen} couple the source $(X,W)$ and target $(Y,R b_I+V)$ as a martingale. Include the label $I$ by conditional disintegration of the target mixture. In particular $X\sim N(0,\Sigma)$, $Y\mid I=i\sim N(0,A_i)$, and the marginal second moments of $V,W$ are bounded independently of $R$. Thus
\[
 \E[Y\mid X]=X,\qquad
 \|\E[b_I\mid X]\|_{L^2}\le(\|W\|_{L^2}+\|V\|_{L^2})/R.
\]
For clarity, taking the conditional expectation of the last coordinates gives $R\E[b_I\mid X]=\E[W-V\mid X]$. Thus a large shift makes the conditional matrix average close to its unconditional value, although $I$ may still depend on the source.

Lift $X=\Sigma^{1/2}G$ with $G$ standard Gaussian by conditionally sampling $G$ given $X$, independently of the other variables. Choose an orthogonal $O$ with $\tr(O^T L\Sigma^{1/2})=\|L\Sigma^{1/2}\|_*$. Set $Z=OG$. Then
\[
 \|L\Sigma^{1/2}\|_*=\E Z^T L Y
 \le \tfrac12\E Z^TD_I Z+\tfrac12\E (LY)^TD_I^\dagger (LY).
\]
The inequality is the elementary square bound on the range of $D_I$. Here $LY$ belongs to this range almost surely. The second expectation before multiplication by $1/2$ is $\sum_i p_i\tr D_i$ since $\E[LYY^TL^T\mid I=i]=D_i^2$ and $D_i^\dagger$ is the Moore--Penrose inverse. For the first expectation, condition on $G$ and use the tag bound and the bound
\[
 \big|\E Z^T(D_I-\bar D)Z\big|\le
 (\E\|Z\|^4)^{1/2}
 \big(\E\|\E[D_I-\bar D\mid G]\|_{\rm F}^2\big)^{1/2}.
\]
Here $\|\cdot\|_{\rm F}$ is the Frobenius norm. The second factor equals $\|\E[b_I\mid X]\|_{L^2}$ by the isometry and the conditional sampling of $G$. The first expectation differs from $\tr\bar D$ by $O(1/R)$ since the Gaussian fourth moment is finite. Let $R\to\infty$ to obtain \eqref{nuc}. The encoding is allowed to depend on $L$ because the hypothesis quantifies over all shifts.
\end{proof}

\section{An explicit scale}\label{sec:explicit}
\begin{prop}\label{quant}
For $c=2-10^{-5000}$ the comparison \eqref{S} holds in \eqref{frame}.
\end{prop}
\begin{proof}
We quantify the rigidity argument by turning a small mean gap into a uniform bound on a fixed ball. Put $e_0=10^{-5000}$, $c=2-e_0$. Suppose a witness exists and use $F,h_i,a_i$ as before, now without the subsequence index. Set $H(y)=\avg h_i(u_i^Ty)$ and $D=H-F$. Then
\[
 0\le \E D(G)\le1-\E F(G)\le10^6 e_0 .
\]
For the last bound use $\E f(G)=1$, change variables to $F$ under a Gaussian of scale $\sigma=2/c$, and bound the difference by integrating \eqref{dom} times $e_0|y|^2e^{e_0|y|^2}$ under the standard Gaussian. Here $1-\sigma^{-2}\le e_0$ and the radial integral is bounded by $50\int_0^\infty r^3(1+r)e^{-r^2/10}\dd r<10^6$.

On the ball of radius $26$, $F,H$ and the one-dimensional $h_i$ on $[-26,26]$ have Lipschitz constants at most $10^{185}$. Use the bounds at radius $27$ and convexity on unit segments. Consequently $D\le 10^{-1200}$ on the ball of radius $25$. Indeed $\operatorname{Lip}(D)\le2\cdot10^{185}$. A larger value would give $D>10^{-1200}/2$ on a ball of radius $10^{-1400}$ of Gaussian mass at least $10^{-2800}e^{-26^2/2}/2>10^{-3000}$, contradicting the mean bound.

Average \eqref{freedom} and the bound on $D$ over a uniform planar disk of radius $\delta=10^{-300}$ about $y$. Write $k_i$ for $h_i$ smoothed by the corresponding one-dimensional projection. The projection density has variation $4/(\pi\delta)$. On $[-20,20]$,
\[
 |k_i-h_i|\le10^{-115},\qquad \operatorname{Lip}(k_i')\le10^{490}.
\]
The derivative bound follows by convolving the bounded a.e. derivative with the translated density. For every triple $\sum t_i=0$, $\max |t_i|\le17$, its representing $y$ has $|y|\le17\sqrt2<24.1$. The smoothed sum at $z=0$ exceeds its value at any $z$ by at most $3\cdot10^{-1200}$. Taking steps $z=\pm10^{-700}$ therefore gives $|\sum_i k_i'(t_i)|\le\eta=10^{-200}$.

Put $d_i(s)=k_i'(s)-k_i'(0)$ and $d=d_1$. Subtract the zero triple. Triples $(s,-s,0)$ in each order yield $|d_i(s)-d_j(s)|\le4\eta$ and $|d(s)+d(-s)|\le6\eta$. Substituting $(s,t,-s-t)$ gives
\[
 |d(s+t)-d(s)-d(t)|\le16\eta
 \quad(|s|,|t|,|s+t|\le17).
\]
On $[-16,16]$, the function $A(s)=\int_0^1(d(s+t)-d(t))\dd t$ is within $16\eta$ of $d(s)$ and $|A'(s)-d(1)|\le16\eta$. Since $A(0)=0$, this proves $|d(s)-s d(1)|\le272\eta$ there. Thus with $a=d(1)/2\ge0$ and $b_i=k_i'(0)$,
\[
 |h_i(t)-a t^2-b_i t|<10^{-110}\qquad(|t|\le16).
\]
We used $0\le h_i(0)\le3D(0)$. Averaging at $\pm1$ gives $a<1000$. Nonnegativity at $\pm10^{-52}$ gives $|b_i|<10^{-48}$. It follows that $\big|F(y)-a\|y\|^2/2\big|<10^{-44}$ on $|y|\le16$.

By \eqref{dom} the omitted Gaussian expectation is at most $50\int_{16}^\infty r(1+r)e^{-r^2/8}\dd r<10^{-7}$. Thus $a>1/2$. Convexity and the lower bound on the circle of radius $0.01$ now give $|a_i|<0.01$ for every $i$. But
\[
 a+10^{-44}\ \ge\ h_i(1)=F(a_i+2u_i)
 \ \ge\ (1.99)^2 a/2-10^{-44},
\]
a contradiction. This completes the quantitative part of Theorem~\ref{eqthree}.
\end{proof}
\section{The threshold under all translations}
\begin{question}
What is the least $c=c_*$ for which \eqref{S} holds in \eqref{frame}? In particular, is the lower bound from the triangular support function sharp?
\end{question}
The translated support function optimizes one family of shifts. A proof of sharpness must control the infimum in Lemma~\ref{leg} for every convex test at that same scale. The rigidity argument uses near equality at the block threshold, where the three components can average to the source pointwise.

\raggedright
\bibliographystyle{plain}
\bibliography{Gaussian-mixtures}
\end{document}